\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,textcomp}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{25A1}{\ensuremath{\square}}
\DeclareUnicodeCharacter{220E}{\ensuremath{\blacksquare}}
\begin{document}
\section{The covering number C(56, 12, 2) is
28}\label{the-covering-number-c56-12-2-is-28}

Tom Ball · Frontier Research Laboratory\\
{30 November 2026}

\textbf{Abstract.} We prove that 28 blocks of 12 points are necessary
and sufficient to cover every pair on 56 points. The upper bound doubles
a known cyclic covering on 28 points. A short counting argument rules
out 27 blocks, even allowing repeats. Lean checks both bounds.

\textbf{Keywords:} covering designs; cyclic coverings; exact covering
numbers; formal verification. \textbf{MSC 2020:} 05B05.

\subsection{1. The result and the
construction}\label{the-result-and-the-construction}

A pair covering of \emph{v} points is an indexed family of
\emph{k}-element subsets, called blocks, such that every pair of
distinct points appears in a block. Write \emph{C}(\emph{v}, \emph{k},
2) for its minimum size.

\textbf{Theorem.} \emph{C}(56, 12, 2) = 28. The lower bound allows
repeated blocks, and the upper bound uses distinct blocks.

The La Jolla Covering Repository records a cyclic (28, 6, 2) covering
{[}1{]}. On labels 0 to 27, use the seed \{0, 1, 4, 15, 20, 22\} and all
28 translates modulo 28. The differences of distinct seed elements
include every nonzero residue modulo 28, so every pair lies in a
translate. Replace each point \emph{j} by the two points \emph{j} and
\emph{j} + 28. Points with different original labels occur together in a
block because those labels do; the two copies of the same label occur
together in every block containing that label. The resulting 28 distinct
blocks of size 12 cover all 1,540 pairs. This construction is known; the
paper's proof of the lower bound does not require the seed to be
optimal.

\subsection{2. Counting around a degree-five
point}\label{counting-around-a-degree-five-point}

Suppose there are 27 blocks. Every point must occur at least five times:
it has 55 other points to meet and can meet at most 11 per occurrence.
Call a degree-five point \emph{tight}. It meets every other point
exactly once. If \emph{L} points are tight and \emph{E} is the total
excess above degree six among the others, counting the 324 point-block
incidences gives \emph{E} = \emph{L} − 12. In particular \emph{L} ≥ 12.

Fix a tight point \emph{x}. Its five blocks partition the other 55
points into five classes of size 11 after removing \emph{x}. Fix one
class \emph{A}, with ℓ tight points and total excess \emph{e} above
degree six among its other members. Write
\emph{n}\textsubscript{\emph{i}} for the occupancy of \emph{A} in each
of the 22 blocks not containing \emph{x}. Their occupancies sum to 55 −
ℓ + \emph{e}, since each class member has exactly one occurrence with
\emph{x}.

\subsection{3. A singleton penalty rules out 27
blocks}\label{a-singleton-penalty-rules-out-27-blocks}

All 11 · 44 = 484 pairs between \emph{A} and the other four classes must
occur in the blocks avoiding \emph{x}. Thus their cross-pair capacity
satisfies

Σ\textsubscript{\emph{i}} \emph{n}\textsubscript{\emph{i}}(12 −
\emph{n}\textsubscript{\emph{i}}) ≥ 484.

Each of the ℓ tight points in \emph{A} has four occurrences away from
\emph{x}. Each of these has occupancy one in \emph{A}: a second class
member would repeat a pair already covered in the class's block through
\emph{x}. These occurrences therefore require at least 4ℓ distinct
singleton intersections.

For any integer \emph{n}, (\emph{n} − 2)(\emph{n} − 3) is nonnegative,
and it equals 2 when \emph{n} = 1. Since \emph{n}(12 − \emph{n}) +
(\emph{n} − 2)(\emph{n} − 3) = 7\emph{n} + 6, summing over the 22 blocks
gives

484 + 8ℓ ≤ 7(55 − ℓ + \emph{e}) + 132, ~ hence ~ 15ℓ ≤ 33 + 7\emph{e}.

Summing over the five classes yields 15(\emph{L} − 1) ≤ 165 + 7(\emph{L}
− 12), or \emph{L} ≤ 12. Thus \emph{L} = 12 and \emph{E} = 0. Each class
has \emph{e} = 0, so 15ℓ ≤ 33 and each contains at most two tight
points. The five classes can hold at most ten, but there are eleven
besides \emph{x}. This contradiction rules out 27 blocks. Any smaller
cover could be padded to 27 by repeating a block, so it is ruled out as
well. ∎

\subsection{4. Reproduction and credits}\label{reproduction-and-credits}

Unpack \texttt{Covering-56-12-2-Proof-v1.zip}, check
\texttt{SHA256SUMS}, and run \texttt{sh\ verify-56.sh} with Lean 4.33.1.
The exact result is \texttt{LowDegreeCovering.Case56.min56\_12}; its
axiom audit reports \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. No Mathlib or SAT solver is required. An optional
Python script checks the construction separately.

Tom Ball directed the project. ChatGPT (OpenAI) assisted in developing
the lower bound, formalizing the proof, verifying the recorded
construction, and preparing the manuscript. This preprint has not been
peer-reviewed and makes no claim of historical priority.

\textbf{{[}1{]}} Daniel M. Gordon, \emph{La Jolla Coverings Repository},
v1.2.1, Zenodo.
\href{https://doi.org/10.5281/zenodo.24119701}{doi:10.5281/zenodo.24119701}.
See also the
\href{https://ljcr.dmgordon.org/cover/show_cover.php?k=6&t=2&v=28}{cyclic
(28, 6, 2) entry}. The seed is reused under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} with
zero-based labels.
\end{document}